\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{enumitem}
\setlist{itemsep=1pt,parsep=1pt,topsep=3pt}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\IG}{\mathrm{IG}}
\newcommand{\WG}{\mathrm{WG}}
\newcommand{\CG}{\mathrm{CG}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\gl}{\underline{g}}
\newcommand{\gu}{\overline{g}}
\newcommand{\e}{\mbox{-}}
\newcommand{\D}{\Delta}
\newcommand{\tH}{\mathsf{H}}
\newcommand{\tS}{\mathsf{S}}
\newcommand{\fact}[1]{\par\smallskip\noindent\textup{(#1)}\ }
\newcommand{\case}[1]{\par\smallskip\noindent\emph{#1}\ }
\definecolor{cbblue}{RGB}{0,114,178}
\definecolor{cborange}{RGB}{213,94,0}
\title{Food webs without loops\\ can still have invasion cycles}
\author{Sebastian Senge\\Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Species arrive one after another, and each arrival may push others out. The invasion graph records which community of species can turn into which other one, and the replacement of communities can go round in a circle exactly when this graph has a cycle. Which food-web topologies ensure an acyclic invasion graph has been stated as an important open problem. We study it for Lotka-Volterra predator-prey systems in which every species limits itself and the interaction matrix is Volterra-Lyapunov stable, in terms of the graph of who eats whom.

The path on six species admits an invasion cycle of length 4, already with all interaction strengths equal to 1.

A graph admits an invasion cycle if one of its components contains a loop, or is a tree in which both colour classes have at least three species.

A graph whose components are stars or stars with one edge subdivided once admits no invasion cycle, whatever the directions of eating, the strengths, the self-limitations and the growth rates.

The remaining trees consist of two centres with a common neighbour and further leaves at both centres. They have no invasion cycle in each of three cases: no centre both eats some of its leaves and is eaten by others; some centre that eats the common neighbour eats none of its leaves; some centre that is eaten by the common neighbour is eaten by none of its leaves. The other cases are open.

Hence every web without loops on at most five species has an acyclic invasion graph, and six is the least number of species of a web without loops that has an invasion cycle. These cycles are statements about invasions between communities. The full system still has one globally attracting equilibrium for each choice of the species present.
\end{abstract}

\section{Introduction}

A community of species changes when a new species arrives. The newcomer may settle beside the others, or it may push some of them out, and then the next species arrives. Does this replacement of communities always come to an end? The \emph{invasion graph} records which community can turn into which other one. The process can go round in a circle exactly when this graph has a directed cycle. Which food-web topologies ensure an acyclic invasion graph is stated as an important open problem in \cite{spaak}, and the question is quoted in \cite{bortolan}. This paper answers it for Lotka-Volterra food webs with self-limitation in terms of the graph of who eats whom, except for one family of trees with at least six species.

\paragraph{Model.} There are $N$ species with abundances $x_i\ge0$ and
\[ x_i'=x_i\,\bigl(b_i+(Ax)_i\bigr),\qquad i=1,\dots,N,\qquad a_{ii}<0 . \]
For each edge $ij$ of a graph $G$ on the species, one of the two species eats the other: $a_{ij}a_{ji}<0$, and ``$i$ eats $j$'' means $a_{ij}>0>a_{ji}$. Species without an edge do not interact, so $a_{ij}=a_{ji}=0$ for them. As in \cite{bortolan}, the matrix $A$ is called \emph{Volterra-Lyapunov stable} (VL stable) if $HA+A^{T}H$ is negative definite for some positive diagonal matrix $H$. Then each set of species has at most one equilibrium with exactly these species, and the whole system has one globally attracting equilibrium for each choice of the species present \cite{bortolan}. So the cycles studied here are cycles of community replacement. They are not lasting oscillations of a system in which all species are present.

A \emph{community} is the set of species of a nonnegative equilibrium $x$. We identify the community with $x$ and write $i\in x$ if $x_i>0$. The \emph{rate} of species $i$ at $x$ is
\[ r_i(x)=b_i+(Ax)_i . \]
It is 0 for the species that are present. The \emph{invasion graph} $\IG$ has the communities as vertices. For $x\ne y$ with sets of species $I$ and $J$ it has the edge $x\to y$ if
\[ r_j(x)>0\ \text{ for all } j\in J\setminus I\qquad\text{and}\qquad r_i(y)<0\ \text{ for all } i\in I\setminus J . \]
The \emph{weak graph} $\WG$ is defined in the same way with $\ge$ and $\le$. The graph $\CG$ of actual connecting orbits satisfies $\IG\subseteq\CG\subseteq\WG$ \cite[Theorem 3.2]{bortolan}. We prove absence of cycles for $\WG$ and presence of cycles for $\IG$, so both statements hold for all three graphs.

A \emph{loop} of $G$ is a closed chain of at least three species in which neighbours interact, whatever the directions of eating. If $G$ has no loops, that is, if $G$ is a forest, then every such $A$ is VL stable \cite{ramirez}: one can choose $H=\operatorname{diag}(h_i)$ with $h_ia_{ij}=-h_ja_{ji}$ along each edge, and then $HA+A^{T}H=2\operatorname{diag}(h_ia_{ii})$.

We say that $G$ \emph{admits a cycle} if some VL stable predator-prey system on $G$ has a cycle in $\IG$, for some choice of who eats whom, of the strengths and of $b$. Otherwise $G$ \emph{forces acyclicity}. A connected bipartite graph has two colour classes. A \emph{subdivided star} is a star with one edge subdivided once, that is, a path $a\e z\e c$ with further leaves at $c$. A \emph{double broom} is a path $a\e z\e c$ with further leaves at both $a$ and $c$. Figure \ref{fig:trees} shows examples.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.95cm,y=0.95cm,v/.style={circle,draw,thick,minimum size=5mm,inner sep=0pt,font=\small},
 l/.style={circle,draw,fill=gray!30,minimum size=2.6mm,inner sep=0pt}]
\begin{scope}
\node[v](a) at (0,0){$a$};\node[v](z) at (0.9,0){$z$};\node[v](c) at (1.8,0){$c$};
\foreach \k/\y in {1/0.7,2/0,3/-0.7}{\node[l](q\k) at (2.6,\y){};\draw[thick](c)--(q\k);}
\draw[thick](a)--(z)--(c);\node[font=\small] at (1.3,-1.35){subdivided star};
\end{scope}
\begin{scope}[shift={(5.1,0)}]
\node[v](a) at (0,0){$a$};\node[v](z) at (0.9,0){$z$};\node[v](c) at (1.8,0){$c$};
\foreach \k/\y in {1/0.7,2/0,3/-0.7}{\node[l](q\k) at (2.6,\y){};\draw[thick](c)--(q\k);}
\foreach \k/\y in {1/0.5,2/-0.5}{\node[l](p\k) at (-0.8,\y){};\draw[thick](a)--(p\k);}
\draw[thick](a)--(z)--(c);\node[font=\small] at (0.9,-1.35){double broom};
\end{scope}
\begin{scope}[shift={(9.7,0)}]
\node[v](0) at (0,0){0};\node[v](1) at (1,0){1};
\node[v](2) at (-0.7,0.7){2};\node[v](3) at (-0.7,-0.7){3};\node[v](4) at (1.7,0.7){4};\node[v](5) at (1.7,-0.7){5};
\draw[thick](2)--(0)--(1)--(4)(3)--(0)(1)--(5);\node[font=\small] at (0.5,-1.35){$\tH$};
\end{scope}
\begin{scope}[shift={(13.6,0)}]
\node[v](0) at (0,-0.1){0};\node[v](3) at (0,0.8){3};\node[v](1) at (-0.85,-0.1){1};\node[v](4) at (-0.85,-0.95){4};
\node[v](2) at (0.85,-0.1){2};\node[v](5) at (0.85,-0.95){5};
\draw[thick](4)--(1)--(0)--(2)--(5)(0)--(3);\node[font=\small] at (0,-1.35){$\tS$};
\end{scope}
\end{tikzpicture}
\caption{A subdivided star, a double broom, and the two trees $\tH$ and $\tS$ used in Section \ref{sec:cycles}.}\label{fig:trees}
\end{figure}

\paragraph{Previous results.} The criteria in \cite{bortolan} for an acyclic graph bound the strength of the interactions or need a symmetric matrix. Theorems \ref{thm:star} and \ref{thm:broom} below allow interactions of any strength.

\paragraph{Results.}

\begin{theorem}[no loops is not enough]\label{thm:path}
The path on 6 species admits a cycle of length 4, already with all interaction strengths equal to 1.
\end{theorem}

\begin{theorem}[graphs that admit cycles]\label{thm:admit}
A graph $G$ admits a cycle if some component of $G$ contains a loop, or is a tree in which both colour classes have at least 3 species.
\end{theorem}

\begin{theorem}[graphs that force acyclicity]\label{thm:star}
If every component of $G$ is a star (a single species and a single pair included) or a subdivided star, then $\WG$ is acyclic for every choice of who eats whom, all strengths, all self-limitations and all $b$.
\end{theorem}

\begin{theorem}[double brooms]\label{thm:broom}
Let $G$ be a double broom with path $a\e z\e c$. Call a centre $a$ or $c$ \emph{mixed} if, among its leaves, it both eats some and is eaten by some. Then $\WG$ is acyclic, for all strengths, self-limitations and $b$, in each of these cases:
\begin{enumerate}[label=(\alph*)]
\item some centre that eats $z$ eats none of its leaves;
\item some centre that is eaten by $z$ is eaten by none of its leaves;
\item no centre is mixed.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:p5}
On the path on 5 species $\WG$ is always acyclic, for all 10 choices of who eats whom (up to reflection of the path).
\end{corollary}
\begin{proof}
The path on 5 species is a double broom in which each centre has only one leaf, so no centre is mixed. Theorem \ref{thm:broom}(c) applies.
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{8.6cm}>{\raggedright\arraybackslash}p{6.6cm}@{}}
\toprule
graph of who eats whom & invasion cycles\\
\midrule
contains a loop & possible\\
tree, both colour classes with at least 3 species & possible\\
\midrule
all components are stars or subdivided stars, in particular every forest with at most 4 species & impossible\\
path on 5 species, and double brooms in which no centre is mixed & impossible\\
double brooms with a mixed centre & impossible in cases (a) and (b) of Theorem \ref{thm:broom}, open otherwise\\
forest whose components are of the kinds above & impossible if it is impossible for each component\\
\bottomrule
\end{tabular}
\caption{Graphs of who eats whom and invasion cycles.}\label{tab:sum}
\end{table}

\paragraph{The cases are complete.} Table \ref{tab:sum} covers all graphs. A tree whose smaller colour class has one vertex is a star. If that class is $\{a,c\}$, then $a$ and $c$ have a unique common neighbour $z$ and all other vertices are leaves at $a$ or $c$, so the tree is a star with one edge subdivided or a double broom. By Lemma \ref{lem:red}(ii) below, a forest forces acyclicity if each of its components does. So every forest with at most 5 species forces acyclicity, and 6 is the least number of species of a web without loops that has an invasion cycle.

The smallest open graph is the path on 5 species with a second leaf at $c$. There, 4 of the 24 choices of who eats whom (up to symmetry) are open. In all of them $c$ is mixed, and $a$ eats its leaf if $a$ eats $z$ and is eaten by its leaf if $z$ eats $a$.

\section{Webs with invasion cycles}\label{sec:cycles}

This section proves Theorems \ref{thm:path} and \ref{thm:admit}. All systems in the examples have the form $A=-\operatorname{diag}(d)+K$ with $d_i>0$ and $K$ skew-symmetric. So $H=\mathrm{Id}$ gives $A+A^{T}=-2\operatorname{diag}(d)$, which is negative definite. The phrase ``$i$ eats $j$ with strength $s$'' means $a_{ij}=s$ and $a_{ji}=-s$. All equilibria and rates in the tables are exact rational numbers.

\subsection{The path on six species}

The species are $0,\dots,5$ on the path $0\e1\e2\e3\e4\e5$. Species 0 and 2 eat 1, species 2 eats 3, and species 3 and 5 eat 4. All strengths are 1, and
\[ d=\bigl(\tfrac1{10},1,\tfrac1{10},\tfrac1{10},1,\tfrac1{10}\bigr),\qquad b=(-1,4,-2,-1,6,-2). \]

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
community & equilibrium & rates of the absent species\\
\midrule
$\{1,2,3,4\}$ & $(164,\,720,\,350,\,976)/221$ & $r_0=-57/221,\ r_5=534/221$\\
$\{1,2,4,5\}$ & $(24,\,20,\,26,\,40)/11$ & $r_0=13/11,\ r_3=-5/11$\\
$\{0,1,4,5\}$ & $(30,\,14,\,26,\,40)/11$ & $r_2=-8/11,\ r_3=15/11$\\
$\{0,1,3,4\}$ & $(30,\,14,\,50,\,16)/11$ & $r_2=42/11,\ r_5=-6/11$\\
\bottomrule
\end{tabular}
\caption{Four communities of the path on six species. The equilibrium lists the abundances of the species of the community in increasing order.}\label{tab:p6}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.72cm,y=1cm,>=stealth,
 on/.style={circle,draw=cbblue,fill=cbblue!25,thick,minimum size=4.6mm,inner sep=0pt,font=\scriptsize},
 off/.style={circle,draw=gray!70,densely dotted,minimum size=4.6mm,inner sep=0pt,font=\scriptsize,text=gray}]
\begin{scope}[shift={(4.0,1.25)}]
\foreach \i in {0,...,5}{\node[circle,draw,thick,minimum size=5mm,inner sep=0pt,font=\small](n\i) at (1.35*\i,0){\i};}
\draw[->,thick](n0)--(n1);\draw[->,thick](n2)--(n1);\draw[->,thick](n2)--(n3);\draw[->,thick](n3)--(n4);\draw[->,thick](n5)--(n4);
\end{scope}
\foreach \nm/\X/\Y/\sA/\sB/\sC/\sD/\sE/\sF in {A/0/0/off/on/on/on/on/off,B/10/0/off/on/on/off/on/on,C/10/-2.2/on/on/off/off/on/on,D/0/-2.2/on/on/off/on/on/off}{
 \begin{scope}[shift={(\X,\Y)}]
 \draw[rounded corners,gray](-0.55,-0.42) rectangle (5.55,0.42);
 \draw[gray!60](0,0)--(5,0);
 \foreach \i/\st in {0/\sA,1/\sB,2/\sC,3/\sD,4/\sE,5/\sF}{\node[\st,fill=white] at (\i,0){\i};
  \node[\st] at (\i,0){\i};}
 \end{scope}}
\draw[->,very thick,cborange](5.75,0)--node[above,font=\small,text=black]{5 enters}node[below,font=\small,text=black]{3 leaves}(9.25,0);
\draw[->,very thick,cborange](12.5,-0.55)--node[right,font=\small,text=black,align=left]{0 enters\\2 leaves}(12.5,-1.65);
\draw[->,very thick,cborange](9.25,-2.2)--node[above,font=\small,text=black]{3 enters}node[below,font=\small,text=black]{5 leaves}(5.75,-2.2);
\draw[->,very thick,cborange](2.5,-1.65)--node[left,font=\small,text=black,align=right]{2 enters\\0 leaves}(2.5,-0.55);
\end{tikzpicture}
\caption{Top: the path on six species, with arrows from the eater to the eaten. Below: the cycle of four communities. Solid circles are present species and dotted circles are absent ones.}\label{fig:cycle}
\end{figure}

\begin{proof}[Proof of Theorem \ref{thm:path}]
Table \ref{tab:p6} lists four communities. We go through the rows in order and from the last row back to the first (Figure \ref{fig:cycle}).
\begin{itemize}
\item Row 1 to row 2: species 5 enters with rate $534/221>0$ in row 1, and species 3 leaves with rate $-5/11<0$ in row 2.
\item Row 2 to row 3: species 0 enters with rate $13/11$ and species 2 leaves with rate $-8/11$.
\item Row 3 to row 4: species 3 enters with rate $15/11$ and species 5 leaves with rate $-6/11$.
\item Row 4 to row 1: species 2 enters with rate $42/11$ and species 0 leaves with rate $-57/221$.
\end{itemize}
These are four edges of $\IG$, and they form a cycle of length 4.
\end{proof}

The mechanism is as follows. Species 0 and 2 compete for resource 1, species 3 and 5 compete for resource 4, and species 2 eats species 3. Consumer 2 beats consumer 0 only when species 3 is there to be eaten, and species 3 beats species 5 only when species 2 is absent.

\subsection{The trees \texorpdfstring{$\tH$}{H} and \texorpdfstring{$\tS$}{S}}\label{sec:HS}

The tree $\tH$ has two adjacent centres with two leaves each. Species 0 eats 1 (strength 3) and 2 (strength 1), species 3 eats 0 (strength 1), species 4 eats 1 (strength 2), and species 1 eats 5 (strength 2). All $d_i=1/10$, and $b=(-3,4,2,-1,-1,3)$. The upper part of Table \ref{tab:HS} shows the cycle
\[ \{0,2\}\to\{0,2,5\}\to\{0,1,5\}\to\{0,1,3\}\to\{1,4\}\to\{1,2,4\}\to\{0,2\} \]
in $\IG$.

The tree $\tS$ has legs of length 2, 2 and 1 at vertex 0. Species 0 eats 1 (strength 3) and 2 (strength 1), species 3 eats 0 (strength 1), species 4 eats 1 (strength 2), and species 2 eats 5 (strength 3). All $d_i=1/10$, and $b=(-3,14,3,-1,-1,11)$. The lower part of Table \ref{tab:HS} shows the cycle
\[ \{0,1,3\}\to\{1,4\}\to\{1,2,4\}\to\{0,1,2,4\}\to\{0,2,5\}\to\{0,2,3\}\to\{0,1,3\} \]
in $\IG$. In both parts each species that enters on a step has a positive rate in the row before the step, and each species that leaves has a negative rate in the row after it.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
community & equilibrium & rates of the absent species\\
\midrule
\multicolumn{3}{@{}l}{tree $\tH$}\\
$\{0,2\}$ & $(170,\,320)/101$ & $r_1=-106/101,\ r_3=69/101,\ r_4=-1,\ r_5=3$\\
$\{0,2,5\}$ & $(170,\,320,\,3030)/101$ & $r_1=5954/101,\ r_3=69/101,\ r_4=-1$\\
$\{0,1,5\}$ & $(7170,\,1540,\,8230)/1301$ & $r_2=-4568/1301,\ r_3=5869/1301,\ r_4=1779/1301$\\
$\{0,1,3\}$ & $(1270,\,1940,\,2690)/1001$ & $r_2=732/1001,\ r_4=2879/1001,\ r_5=-877/1001$\\
$\{1,4\}$ & $(240,\,790)/401$ & $r_0=-483/401,\ r_2=2,\ r_3=-1,\ r_5=723/401$\\
$\{1,2,4\}$ & $(240,\,8020,\,790)/401$ & $r_0=7537/401,\ r_3=-1,\ r_5=723/401$\\
\midrule
\multicolumn{3}{@{}l}{tree $\tS$}\\
$\{0,1,3\}$ & $(610,\,1720,\,4670)/143$ & $r_2=-181/143,\ r_4=3297/143,\ r_5=11$\\
$\{1,4\}$ & $(340,\,2790)/401$ & $r_0=-183/401,\ r_2=3,\ r_3=-1,\ r_5=11$\\
$\{1,2,4\}$ & $(340,\,12030,\,2790)/401$ & $r_0=11847/401,\ r_3=-1,\ r_5=-79$\\
$\{0,1,2,4\}$ & $(118470,\,26240,\,57330,\,110790)/41401$ & $r_3=77069/41401,\ r_5=283421/41401$\\
$\{0,2,5\}$ & $(570,\,330,\,110)/91$ & $r_1=-436/91,\ r_3=479/91,\ r_4=-1$\\
$\{0,2,3\}$ & $(370,\,2330,\,1690)/201$ & $r_1=568/67,\ r_4=-1,\ r_5=-1593/67$\\
\bottomrule
\end{tabular}
\caption{The communities of the cycles for $\tH$ and $\tS$, in the notation of Table \ref{tab:p6}.}\label{tab:HS}
\end{table}

\subsection{Directed food cycles}\label{sec:loop}

Let $k\ge3$ and let species $i$ eat species $i+1$ (modulo $k$) with strength 2, with $d_i=1$ and $b_i=1$ for all $i$. Let $x^{(i)}$ be the equilibrium in which only species $i$ is present, with abundance 1. At $x^{(i+1)}$ the rate of species $i$ is $1+2=3>0$, and at $x^{(i)}$ the rate of species $i+1$ is $1-2=-1<0$. So $x^{(i+1)}\to x^{(i)}$ is an edge of $\IG$ for each $i$, and these $k$ edges form a cycle.

\subsection{Extension to larger graphs}

\begin{lemma}\label{lem:ext}
If a subgraph $G'$ of $G$ (not necessarily induced) admits a cycle, so does $G$.
\end{lemma}
\begin{proof}
Take a VL stable system on $G'$ with matrix $A'$ and diagonal matrix $H'$ and a cycle in $\IG$. Give each vertex $i$ outside $G'$ the values $a_{ii}=-1$ and $b_i=0$, and give the two entries of each edge of $G$ that is not in $G'$ the values $\pm\varepsilon$.

For $\varepsilon=0$ the matrix is block diagonal and VL stable. The communities of the cycle are still equilibria. An edge $x\to y$ of $\IG$ only involves the rates of species in $\supp x\cup\supp y$, so the cycle is still in $\IG$. It is given by finitely many strict inequalities between quantities that depend continuously on $\varepsilon$, and VL stability with a fixed diagonal matrix is an open condition. So both persist for small $\varepsilon>0$.
\end{proof}

\begin{lemma}\label{lem:trees}
A tree in which both colour classes have at least 3 vertices contains the path $P_6$ on six vertices, $\tH$ or $\tS$.
\end{lemma}
\begin{proof}
Let the classes be $X$ and $Y$. Suppose $|X|+|Y|>6$, say $|X|>3$. If $X$ contains a leaf, delete it. If not, every vertex of $X$ has degree at least 2, so the number of edges satisfies $|X|+|Y|-1\ge2|X|$, and $|Y|\ge|X|+1>3$. Some leaf exists, it lies in $Y$, and we delete it. In both cases both classes keep at least 3 vertices. Repeat this until $|X|=|Y|=3$.

There are six trees on 6 vertices. The star has classes of sizes 1 and 5. The subdivided star has classes of sizes 2 and 4, and so has the path on 5 vertices with an extra leaf at its second vertex. The other three are $P_6$, $\tH$ and $\tS$, each with classes of sizes 3 and 3. So the tree that remains is one of these three.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:admit}]
If $G$ contains a cycle of length $k$, use Section \ref{sec:loop} and Lemma \ref{lem:ext}. If a component of $G$ is a tree in which both classes have at least 3 vertices, it contains $P_6$, $\tH$ or $\tS$ by Lemma \ref{lem:trees}. Each of these admits a cycle by Theorem \ref{thm:path} and Section \ref{sec:HS}, and Lemma \ref{lem:ext} applies again.
\end{proof}

\section{Tools for forests}\label{sec:tools}

\paragraph{Normal form.} On a forest, multiply row $i$ of $A$ and $b_i$ by the number $h_i>0$ of the introduction. The signs of the rates and all equilibria are unchanged, and $A$ becomes $-\operatorname{diag}(d)+K$ with $K$ skew-symmetric and $d>0$. Next, take $e_i>0$, substitute $e_ix_i$ for $x_i$ and multiply row $i$ by $e_i$. This keeps the form and multiplies $K_{ij}$ by $e_ie_j$. Along a tree the $e_i$ can be chosen so that all nonzero entries of $K$ become $\pm1$. So from now on
\begin{equation}\label{eq:normal}
r_i=\beta_i-d_ix_i+\sum_{j\sim i}K_{ij}x_j,\qquad K_{ij}=\begin{cases}1&\text{if $i$ eats $j$,}\\-1&\text{if $j$ eats $i$.}\end{cases}
\end{equation}

\paragraph{Language.} For an edge $x\to y$ of $\WG$ and a quantity $q$ write $\D q=q(y)-q(x)$. A species \emph{enters} if it is in $\supp y\setminus\supp x$. Then its rate at $x$ is $\ge0$. A species \emph{leaves} if it is in $\supp x\setminus\supp y$. Then its rate at $y$ is $\le0$, and we also say that it leaves \emph{at} $y$. A species \emph{occurs} on a cycle if it is present in some of its communities, and it \emph{varies} if it is present in some but not all of them.

\begin{lemma}[reductions]\label{lem:red}
Suppose that $\WG$ of a forest system has a cycle. Then a system on a subforest has a cycle in $\WG$ for which the subforest is connected, every vertex occurs, and every leaf of the subforest varies. If the forest has only stars and subdivided stars as components, so has each subforest.
\end{lemma}
\begin{proof}
Among all systems on subforests and their cycles in $\WG$, choose one with the least number of vertices.
\begin{enumerate}[label=(\roman*)]
\item A vertex that is never present can be deleted.
\item Suppose the forest is a disjoint union $F_1\cup F_2$. Each edge of $\WG$ projects to an edge of $\WG$ or to an equality on each $F_i$, so the cycle projects to closed walks. One of them is not constant, and a nonconstant closed walk contains a cycle once repetitions are removed.
\item Let $\ell$ be a leaf with neighbour $c$ that is present in all communities. Then $d_\ell x_\ell=\beta_\ell+K_{\ell c}x_c$ at all of them, whether $c$ is present or not. We insert this into $r_c$. Since $K_{c\ell}K_{\ell c}=-1$,
\[ r_c=\Bigl(\beta_c+\frac{K_{c\ell}\beta_\ell}{d_\ell}\Bigr)-\Bigl(d_c+\frac1{d_\ell}\Bigr)x_c+(\text{terms of the other neighbours of }c). \]
All other rates are unchanged. So deleting $\ell$ and changing $\beta_c$ and $d_c$ in this way gives a system on a smaller forest with the same equilibria and rates of the remaining species, and hence with a cycle.
\end{enumerate}
Minimality excludes (i), a disconnected forest by (ii), and (iii). A forest of one vertex has no cycle: the edge $\emptyset\to\{1\}$ needs $\beta_1\ge0$, the edge $\{1\}\to\emptyset$ needs $\beta_1\le0$, and the community $\{1\}$ needs $\beta_1>0$. The last claim is clear.
\end{proof}

\begin{lemma}\label{lem:const}
Let $Y$ be a set of pairwise non-interacting species and $X$ the set of the other species. There is no cycle of $\WG$ on which $x_i$ is constant for every $i\in X$.
\end{lemma}
\begin{proof}
For $\ell\in Y$ the number $\rho_\ell=\beta_\ell+\sum_{j\in X}K_{\ell j}x_j$ is constant on the cycle. If $\ell$ is present somewhere, then $\rho_\ell=d_\ell x_\ell>0$ there. To leave, $\ell$ needs $\rho_\ell\le0$. So no species leaves, the supports only grow, and the cycle cannot close.
\end{proof}

\begin{lemma}[one centre]\label{lem:centre}
Let $c$ be a vertex whose neighbours are leaves, plus possibly one further vertex $z$. Let $P$ be the sum of $x_\ell$ over the leaves $\ell$ that eat $c$, and let $f=K_{cz}x_z$ (with $f=0$ if there is no $z$). For every edge $x\to y$ of $\WG$:
\begin{itemize}
\item if $\D x_c<0$, then $\D P\ge\D f+d_c|\D x_c|$;
\item if $\D x_c\ge0$, then $\D P\ge0$.
\end{itemize}
\end{lemma}
\begin{proof}
Let $Q$ be the sum of $x_\ell$ over the leaves eaten by $c$. Then $r_c=\beta_c-d_cx_c+Q-P+f$.

Let $\D x_c<0$. Then $c$ is present at $x$, so $r_c(x)=0$, and $r_c(y)\le0$. Hence
\[ d_c|\D x_c|+\D Q-\D P+\D f\le0 . \]
A leaf $\ell$ that is eaten by $c$ and present at $x$ has $\beta_\ell-x_c(x)>0$, so also $\beta_\ell-x_c(y)>0$. It cannot leave, and its abundance $(\beta_\ell-x_c)/d_\ell$ rises. So $\D Q\ge0$, and the claim follows.

Let $\D x_c\ge0$. A leaf $\ell$ that eats $c$ and is present at $x$ has $\beta_\ell+x_c(x)>0$. So it cannot leave, and its abundance $(\beta_\ell+x_c)/d_\ell$ does not fall. So $\D P\ge0$.
\end{proof}

\begin{proposition}[stars]\label{prop:star}
The graph $\WG$ of a star is acyclic.
\end{proposition}
\begin{proof}
Let $c$ be the centre and use Lemma \ref{lem:centre} with $f=0$. The quantity $P$ never decreases, and it increases strictly when $\D x_c<0$. On a cycle $P$ is therefore constant, so $x_c$ never falls, and so $x_c$ is constant. This contradicts Lemma \ref{lem:const} with $X=\{c\}$.
\end{proof}

\section{Two monotone quantities}\label{sec:mono}

Let $T$ be a path $a\e z\e c$ with arbitrary further leaves at $a$ and at $c$, possibly none. In the rest of the paper ``leaves of $a$'' and ``leaves of $c$'' always means these further leaves, and
\[ u=x_a,\qquad v=x_c,\qquad w=x_z . \]
A leaf of a centre is a \emph{prey leaf} if the centre eats it and a \emph{predator leaf} if it eats the centre. Let $P_a$ and $P_c$ be the total abundances of the predator leaves of $a$ and of $c$. Species $z$ is not counted in them.

\begin{lemma}\label{lem:mono}
\begin{enumerate}[label=(\alph*)]
\item Let $z$ eat $a$ and $c$, and let $a$ have no predator leaves. Then $\WG$ is acyclic.
\item Let $a$ eat $z$, let $z$ eat $c$, and let $c$ have no predator leaves. Then $\WG$ is acyclic.
\item Let $z$ eat $a$ and $c$. Call an edge $x\to y$ of $\WG$ \emph{special} if $z$ enters, $a,c\in\supp x$, and $P_a>0$, $P_c>0$ at $x$. Along every edge that is not special, $P_a+P_c+w$ does not decrease, and it increases if $\D u<0$ or $\D v<0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) In Lemma \ref{lem:centre} we have $f=-w$ for both centres, and $d_zw=\beta_z+u+v$ when $z$ is present. Let $W=P_c+w$.

If $\D v<0$, Lemma \ref{lem:centre} at $c$ gives $\D P_c+\D w\ge d_c|\D v|>0$.

If $\D v\ge0$, then $\D P_c\ge0$. When $\D u<0$, Lemma \ref{lem:centre} at $a$ with $P_a=0$ gives $0\ge-\D w+d_a|\D u|$, so $\D w>0$. When $\D u\ge0$, the sum $u+v$ does not fall, so $z$ does not leave and $\D w\ge0$.

So $\D W\ge0$ always, and $\D W>0$ if $\D u<0$ or $\D v<0$. On a cycle $W$ is constant, so $u$ and $v$ never fall and are constant. This contradicts Lemma \ref{lem:const} with $X=\{a,c\}$.

(b) Here $f=w$ at $a$ and $f=-w$ at $c$, and $d_zw=\beta_z+v-u$ when $z$ is present. We show that $P_a$ never falls, and that it rises if $\D u<0$.

If $\D u\ge0$, this is Lemma \ref{lem:centre}. Let $\D u<0$. Then $\D P_a\ge\D w+d_a|\D u|$, so it suffices that $\D w\ge0$. If $\D v<0$, Lemma \ref{lem:centre} at $c$ with $P_c=0$ gives $0\ge-\D w+d_c|\D v|$, so $\D w>0$. If $\D v\ge0$, then $v-u$ rises, so $z$ does not leave, and $\D w\ge0$ whether $z$ is present, absent or enters.

On a cycle $P_a$ is therefore constant, and so $u$ is constant. Then $a$ and its leaves act on the rest only through the constant $u$. The communities restricted to $z$, $c$ and the leaves of $c$ are communities of the star with centre $c$ in which $\beta_z$ is replaced by $\beta_z-u$, and weak edges project to weak edges or equalities. By Proposition \ref{prop:star} this projected closed walk is constant. So $u,v,w$ are constant, which contradicts Lemma \ref{lem:const} with $X=\{a,c,z\}$.

(c) Let $W=P_a+P_c+w$. As in (a), $f=-w$ at both centres.

If $\D u,\D v\ge0$, then $\D P_a,\D P_c\ge0$, species $z$ does not leave and $\D w\ge0$. So $\D W\ge0$.

If $\D u<0\le\D v$, then $\D P_a+\D w>0$ and $\D P_c\ge0$, so $\D W>0$. The case $\D v<0\le\D u$ is symmetric.

Let $\D u,\D v<0$. Then $\D P_a>-\D w$ and $\D P_c>-\D w$. If $\D w\le0$, adding these gives $\D W>-\D w\ge0$. If $\D w>0$, then $z$ must enter, because $u+v$ falls. If moreover $\D P_a\ge0$ or $\D P_c\ge0$, then $\D W>0$ by the other inequality. So $\D W\le0$ requires $\D P_a<0$ and $\D P_c<0$, and hence $P_a,P_c>0$ at $x$. Also $a,c\in\supp x$, because $u$ and $v$ fall. So the edge is special.
\end{proof}

\section{Thresholds and levels}\label{sec:levels}

Sections \ref{sec:proofstar} and \ref{sec:proofbroom} use the following notation for a cycle of $\WG$ on the tree $T$ of Section \ref{sec:mono}. Let $q\in\{a,c\}$ be a centre. We assume that \emph{every species occurs and every leaf of $q$ varies} on the cycle.

For a leaf $\ell$ of $q$ let $\theta_\ell=\beta_\ell$ if it is a prey leaf and $\theta_\ell=-\beta_\ell$ if it is a predator leaf. If $s$ is the abundance of $q$ and $\ell$ is present, then
\[ x_\ell=\frac{\theta_\ell-s}{d_\ell}>0\ \text{ for a prey leaf,}\qquad x_\ell=\frac{s-\theta_\ell}{d_\ell}>0\ \text{ for a predator leaf.} \]

\fact{F1} On an edge $x\to y$, a prey leaf that leaves has $\theta_\ell\le y_q$, and one that enters has $\theta_\ell\ge x_q$. A predator leaf that leaves has $\theta_\ell\ge y_q$, and one that enters has $\theta_\ell\le x_q$.

\fact{F2} We have $\theta_\ell>0$ for prey leaves, since they occur, and $\theta_\ell\ge0$ for predator leaves, since they leave somewhere. So a predator leaf is present only if its centre is present.

\fact{F3} If the prey leaf with the largest $\theta_\ell$ leaves at $y$, then no prey leaf of $q$ is present at $y$, because a present one has $\theta_\ell>y_q$. If the predator leaf with the smallest $\theta_\ell$ leaves at $y$, then no predator leaf of $q$ is present at $y$.

\smallskip
Write $(\cdot)^+=\max(\cdot,0)$. For a community $t$ and a level $s\ge0$ let
\[ p_t(s)=\sum_{\text{prey leaves }\ell\in t}\frac{(\theta_\ell-s)^+}{d_\ell},\qquad n_t(s)=\sum_{\text{predator leaves }\ell\in t}\frac{(s-\theta_\ell)^+}{d_\ell},\qquad G(s)=\beta_q-d_qs, \]
\[ g_t=G+p_t-n_t,\qquad \gu_t=G+p_t,\qquad \gl_t=G-n_t . \]
So $\gl_t\le g_t\le\gu_t$ and $\gl_t\le G\le\gu_t$. All of these functions are continuous and strictly decreasing in $s$, and $G$ does not depend on $t$. If $t$ has no predator leaves of $q$, then $g_t=\gu_t\ge G$. If $t$ has no prey leaves of $q$, then $g_t=\gl_t\le G$. Where the centre must be named we write $g^a_t$, $g^c_t$, $G^a$, $G^c$.

\fact{F4} Let $f=w$ if $q$ eats $z$ and $f=-w$ if $z$ eats $q$. The rate of $q$ at $t$ is $g_t(s)+f(t)$ with $s$ the abundance of $q$ at $t$, also if $q$ is absent and $s=0$. So $g_t(s)+f(t)=0$ if $q\in t$. If $q$ leaves at $t$, then $g_t(0)+f(t)\le0$, and hence $g_t(s')+f(t)\le0$ for all $s'\ge0$.

\fact{F5} Let $x\to y$ be an edge and $s\ge0$ a fixed level. By (F1), $p_t(s)$ falls only if a prey leaf with $\theta_\ell>s$ leaves, and then $y_q>s$. The value $n_t(s)$ falls only if a predator leaf with $\theta_\ell<s$ leaves, and then $y_q<s$ and $q\in x$. The value $p_t(s)$ rises only if a prey leaf with $\theta_\ell>s$ enters, and $n_t(s)$ rises only if a predator leaf with $\theta_\ell<s$ enters.

\section{Proof of Theorem \ref{thm:star}}\label{sec:proofstar}

Suppose that a graph as in Theorem \ref{thm:star} has a cycle in $\WG$. By Lemma \ref{lem:red} and Proposition \ref{prop:star} we may assume that the graph is a subdivided star $a\e z\e c$ with further leaves at $c$, that every species occurs, and that \emph{$a$ and all leaves of $c$ vary}. (If $c$ has no further leaf, the graph is a star with centre $z$.) There are four types.
\begin{itemize}
\item Species $z$ eats $a$ and $c$: this is excluded by Lemma \ref{lem:mono}(a).
\item Species $c$ eats $z$, and $z$ eats $a$: this is excluded by Lemma \ref{lem:mono}(b) with $a$ and $c$ exchanged, since $a$ has no leaves.
\item Species $a$ eats $z$, and $z$ eats $c$: \emph{type C}, Section \ref{sec:starC}.
\item Species $a$ and $c$ eat $z$: \emph{type D}, Section \ref{sec:starD}.
\end{itemize}
We use Section \ref{sec:levels} for the centre $q=c$. Let $\kappa=-\beta_a$. In types C and D we have $r_a=-\kappa-d_au+w$.

\fact{A} \emph{If $a$ is present, then $w=\kappa+d_au>\kappa$. If $a$ leaves at $y$, then $w(y)\le\kappa$.} Since $a$ varies, it leaves somewhere, so $\kappa\ge0$. Hence $w>0$ whenever $a$ is present, that is, \emph{$z$ is present whenever $a$ is}.

\subsection{Type C: \texorpdfstring{$a$}{a} eats \texorpdfstring{$z$}{z}, and \texorpdfstring{$z$}{z} eats \texorpdfstring{$c$}{c}}\label{sec:starC}

Here $f=-w$, so (F4) reads $g_t(v)=w$ if $c\in t$, and $g_t(0)\le w$ if $c$ leaves at $t$. With $\theta=-\beta_z$ and $d=d_z$ we have $r_z=v-u-\theta-dw$.

\case{Species $z$ is always present.} We show that $P_c$ never falls, and that it rises if $\D v<0$. For $\D v\ge0$ this is Lemma \ref{lem:centre}. Let $\D v<0$. Lemma \ref{lem:centre} gives $\D P_c\ge-\D w+d_c|\D v|$. If $\D w>0$, then $d\,\D w=\D v-\D u$ forces $\D u<0$, and Lemma \ref{lem:centre} at $a$ (which has no predator leaves, with $f=w$) gives $0\ge\D w+d_a|\D u|>0$, a contradiction. So $\D w\le0$ and $\D P_c>0$.

On a cycle $v$ is therefore constant. The restriction to $\{a,z\}$ is a closed weak walk of a star system with $\beta_z$ replaced by $\beta_z+v$, and it is constant by Proposition \ref{prop:star}. Now $u,v,w$ are constant, which contradicts Lemma \ref{lem:const}.

\case{Species $z$ varies.} Suppose $z$ leaves at $e$. Then $z\notin e$, so $a\notin e$ by (A), and $v(e)\le\theta$. So $\theta\ge0$. Put
\[ v^*=\theta+d\kappa\ge\theta\ge0,\qquad \chi_t=g_t(v^*). \]

\fact{C1} \emph{If $a\in t$, then $c\in t$, $v>v^*$ and $\chi_t>\kappa$.} Species $z$ is present, so $v=\theta+u+dw>\theta+d\kappa=v^*\ge0$. By (F4) $g_t(v)=w>\kappa$, and $g_t$ is decreasing.

\fact{C2} \emph{If $a$ leaves at $y$, then $\chi_y\le\kappa$.} By (C1), $z$ and $c$ are present before. By (A), $w(y)\le\kappa$. If $z\in y$, then $v=\theta+dw\le v^*$. If $z\notin y$, then $z$ leaves, so $v\le\theta\le v^*$. If $c\in y$, then $\chi_y\le g_y(v)=w\le\kappa$. If $c$ leaves, then $\chi_y\le g_y(0)\le w\le\kappa$.

\fact{C3} \emph{If a predator leaf with $\theta_\ell<v^*$ leaves at $y$, then $\chi_y\le\kappa$.} Here $v(y)\le\theta_\ell<v^*$, so $a\notin y$ by (C1). If $z\in y$, then $w=(v-\theta)/d<\kappa$. Otherwise $w=0\le\kappa$. By (F2) $c$ was present before. If $c\in y$, then $\chi_y\le g_y(v)=w\le\kappa$. If $c$ leaves, then $\chi_y\le g_y(0)\le w\le\kappa$.

\smallskip
Since $a$ varies, (C1) and (C2) show that $\chi$ takes values $>\kappa$ and values $\le\kappa$. So there is an edge $x\to y$ with $\chi_x\le\kappa<\chi_y$. By (F5) the value at $v^*$ can only rise if a prey leaf with $\theta_\ell>v^*$ enters or a predator leaf with $\theta_\ell<v^*$ leaves. The latter is excluded by (C3). So there are prey leaves with $\theta_\ell>v^*$. Let $\Theta>v^*$ be the largest $\theta_\ell$ among the prey leaves, and let that prey leaf leave at $y_1$. Then $v(y_1)\ge\Theta>v^*$, so $c\in y_1$. By (F3) there is no prey leaf in $y_1$, and by (F4) $G(v(y_1))\ge g_{y_1}(v(y_1))=w(y_1)$.

\case{Case $z\in y_1$.} If $a\in y_1$, then $w(y_1)>\kappa$ by (A). If not, then $w(y_1)=(v(y_1)-\theta)/d>\kappa$. So $G(v^*)>G(v(y_1))\ge w(y_1)>\kappa$. Since $\chi_t\le\kappa$ for some $t$, some predator leaf with $\theta_\ell<v^*$ exists, since otherwise $\chi_t\ge G(v^*)$ for all $t$. The predator leaf with the smallest $\theta_\ell$ leaves at some $y_2$, where no predator leaf is present. So $\chi_{y_2}\ge G(v^*)>\kappa$, which contradicts (C3).

\case{Case $z\notin y_1$.} Go back from $y_1$ along the cycle to the first community $e$ whose predecessor $e^-$ contains $z$. Species $z$ is absent from $e$ up to $y_1$, and by (A) so is $a$. At $e$ species $z$ leaves, and $v(e)\le\theta$. We have $c\in e^-$: if $a\in e^-$ this is (C1), and otherwise $v(e^-)=\theta+d\,w(e^-)>\theta\ge0$. So by (F4) with $w(e)=0$, either $g_e(v(e))=0$ or $g_e(0)\le0$. Both give $g_e(\theta)\le0$, and hence $\gl_e(\theta)\le0$.

At $y_1$ there are no prey leaves, so $\gl_{y_1}=g_{y_1}$. Since $w(y_1)=0$, we have $g_{y_1}(v(y_1))=0$, and $v(y_1)>v^*\ge\theta$ gives $\gl_{y_1}(\theta)>0$. In particular $e\ne y_1$. So between $e$ and $y_1$ there is an edge $x\to y$ with $\gl_x(\theta)\le0<\gl_y(\theta)$, and on it a predator leaf with $\theta_\ell<\theta$ leaves. So $v(y)\le\theta_\ell<\theta$, and $c$ was present before. As $w(y)=0$, either $g_y(v(y))=0$ or $g_y(0)\le0$. So $g_y(\theta)\le0$ and $\gl_y(\theta)\le0$, a contradiction. This excludes type C.

\subsection{Type D: \texorpdfstring{$a$}{a} and \texorpdfstring{$c$}{c} eat \texorpdfstring{$z$}{z}}\label{sec:starD}

Here $f=w$, so (F4) reads $g_t(v)=-w$ if $c\in t$, and $g_t(0)\le-w$ if $c$ leaves at $t$. With $\theta=\beta_z$ and $d=d_z$ we have $r_z=\theta-u-v-dw$. Put $v^*=\theta-d\kappa$ and $\chi_t=g_t(v^*)$, which makes sense because $v^*>0$ by the first fact.

\fact{D1} \emph{If $a\in t$, then $v<v^*$.} Species $z$ is present and $v=\theta-u-dw<\theta-d\kappa$. Since $a$ occurs, $v^*>0$, and $\theta\ge v^*>0$.

\fact{D2} \emph{If $v(y)\ge v^*$, then $\chi_y\ge-\kappa$.} We have $c\in y$ since $v^*>0$. If $z\in y$, then $w=(\theta-u-v)/d\le\kappa$. Otherwise $w=0\le\kappa$. By (F4) $\chi_y\ge g_y(v)=-w\ge-\kappa$.

\fact{D3} \emph{If $z\in y$, $v(y)<v^*$, and $c$ is in $y$ or leaves at $y$, then $\chi_y<-\kappa$.} If $a\in y$, then $w>\kappa$ by (A). Otherwise $w=(\theta-v)/d>\kappa$. If $c\in y$, then $\chi_y<g_y(v)=-w<-\kappa$. If $c$ leaves, then $\chi_y<g_y(0)\le-w<-\kappa$.

\fact{D4} \emph{If $a$ leaves at $y_0$, then $v(y_0)\ge v^*$, so $c\in y_0$ and $\chi_{y_0}\ge-\kappa$.} By (A), $w(y_0)\le\kappa$. If $z\in y_0$, then $v=\theta-dw\ge\theta-d\kappa$. If not, then $z$ leaves, since it was present by (A), and so $v\ge\theta\ge v^*$. Now use (D2).

\fact{D5} \emph{We have $\chi_t<-\kappa$ for some $t$.} Suppose not. By (D1), (D3) and (A), $c$ is absent whenever $a$ is present. Since $a$ occurs and $c\in y_0$ in (D4), species $c$ leaves on some edge $x\to y$. Then $a\notin x$, and $v(y)=0<v^*$. By (D3) $z\notin y$, so $a\notin y$. If $z\in x$, then $z$ leaves at $y$ with $u=v=0$, which needs $\theta\le0$, a contradiction. So $z\notin x$, and $g_x(v(x))=0$ with $v(x)>0$, so $g_x(0)>0$. No prey leaf leaves, since that needs $\theta_\ell\le v(y)=0$. At level 0 predator leaves contribute 0, because $\theta_\ell\ge0$. So $g_y(0)\ge g_x(0)>0$. But $c$ leaves with $w(y)=0$, which needs $g_y(0)\le0$, a contradiction.

\smallskip
By (D4) and (D5) there is an edge $x\to y$ with $\chi_x\ge-\kappa>\chi_y$. On it a prey leaf with $\theta_\ell>v^*$ leaves or a predator leaf with $\theta_\ell<v^*$ enters. In the first case $v(y)\ge\theta_\ell>v^*$, which contradicts (D2). So there are predator leaves with $\theta_\ell<v^*$. Let the one with the smallest $\theta_\ell$ leave at $y_2$. Then $v(y_2)<v^*$, species $c$ was present before, and $y_2$ has no predator leaves.

\case{Case $z\in y_2$.} By (D3) $G(v^*)\le\chi_{y_2}<-\kappa$. By (D4) $\chi_t\ge-\kappa$ for some $t$, so some prey leaf with $\theta_\ell>v^*$ exists. The one with the largest $\theta_\ell$ leaves at some $y_1$ with $v(y_1)>v^*$, and $y_1$ has no prey leaves. So $\chi_{y_1}\le G(v^*)<-\kappa$, which contradicts (D2).

\case{Case $z\notin y_2$.} Go back from $y_2$ to the first community $e$ whose predecessor contains $z$. It exists since $z$ occurs. Species $z$ and $a$ are absent from $e$ up to $y_2$. At $e$ species $z$ leaves, so $v(e)\ge\theta>0$, $c\in e$ and $g_e(v(e))=0$. As $v^*\le\theta\le v(e)$, we get $g_e(v^*)\ge0$ and hence $\gu_e(v^*)\ge0$.

At $y_2$ there are no predator leaves, so $\gu_{y_2}=g_{y_2}$. Either $g_{y_2}(v(y_2))=0$ with $v(y_2)<v^*$, or $g_{y_2}(0)\le0$ with $0<v^*$. So $\gu_{y_2}(v^*)<0$, and in particular $e\ne y_2$. So between $e$ and $y_2$ there is an edge $x\to y$ with $\gu_x(v^*)\ge0>\gu_y(v^*)$, on which a prey leaf with $\theta_\ell>v^*$ leaves. Then $v(y)\ge\theta_\ell>v^*$, so $c\in y$ and $g_y(v(y))=0$. So $\gu_y(v^*)\ge g_y(v^*)>0$, a contradiction. This excludes type D and proves Theorem \ref{thm:star}. \qed

\section{Proof of Theorem \ref{thm:broom}}\label{sec:proofbroom}

Let the tree be a double broom, with at least one leaf at each of the centres $a$ and $c$. Case (b) is contained in Lemma \ref{lem:mono}, up to exchange of $a$ and $c$: part (a) covers it if $z$ eats both centres, and part (b) if $z$ eats only one of them. Section \ref{sec:casea} proves case (a) and Section \ref{sec:casec} proves case (c).

\subsection{Set-up}

Suppose that some system as in Theorem \ref{thm:broom} has a cycle in $\WG$, and reduce it by Lemma \ref{lem:red}. The subforest is a star or subdivided star, which is excluded by Theorem \ref{thm:star}, or a double broom with the same $z,a,c$ and fewer or equally many leaves, for which the condition (a), (b) or (c) still holds. So we may assume that \emph{every species occurs and every leaf varies}. Then Section \ref{sec:levels} applies to both centres. We write $d=d_z$.

\begin{lemma}\label{lem:leave}
Let $x\to y$ be an edge with $z\notin y$ on which a centre leaves. Then the centre eats $z$, and $z\in x$.
\end{lemma}
\begin{proof}
Suppose not, and let $q$ be the centre. Then $f(x)\le0$ in (F4): $f(x)=0$ if $z\notin x$, and $f(x)=-w(x)$ if $z$ eats $q$. At $x$ this gives $g_x(x_q)=-f(x)\ge0$ with $x_q>0$, so $g_x(0)>0$. At $y$ the abundance of $q$ is 0, and no prey leaf leaves by (F1) and (F2). Predator leaves contribute 0 at level 0, since $\theta_\ell\ge0$. So $g_y(0)\ge g_x(0)>0$. But $f(y)=0$ and the centre leaves, so $g_y(0)\le0$, a contradiction.
\end{proof}

\subsection{A monotone quantity and exceptional edges}

Up to exchange of $a$ and $c$ there are three types, listed in Table \ref{tab:types} with a quantity $\Phi$ and the definition of an \emph{exceptional} edge.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lllll@{}}
\toprule
type & & rate of $z$ & $\Phi$ & exceptional edge: $z$ enters and\\
\midrule
D & $a$ and $c$ eat $z$ & $\theta-u-v-dw$ & $P_a+P_c-w$ & $\D u\ge0$, $\D v\ge0$\\
C & $a$ eats $z$, $z$ eats $c$ & $v-u-\theta-dw$ & $P_a+P_c$ & $\D u\ge0$, $\D v<0$\\
Z & $z$ eats $a$ and $c$ & $u+v-\zeta-dw$ & $P_a+P_c+w$ & $\D u<0$, $\D v<0$\\
\bottomrule
\end{tabular}
\caption{The three types of double brooms. Here $\theta=\beta_z$ in type D, $\theta=-\beta_z$ in type C and $\zeta=-\beta_z$ in type Z.}\label{tab:types}
\end{table}

\begin{lemma}\label{lem:phi}
On every edge of $\WG$ that is not exceptional, $\Phi$ does not fall, and it rises if $\D u<0$ or $\D v<0$. Every cycle of $\WG$ contains an exceptional edge. So $z$ varies on every cycle.
\end{lemma}
\begin{proof}
For type Z the first claim follows from the proof of Lemma \ref{lem:mono}(c): there the claim is obtained in all cases except when $\D u,\D v<0$ and $z$ enters.

For the other types we use Lemma \ref{lem:centre}: $\D P_a\ge0$ if $\D u\ge0$, and $\D P_a>\D f$ if $\D u<0$, with $f$ taken at the centre $a$. The same holds for $c$ and $\D v$.

\emph{Type D.} Here $f=w$ at both centres.
\begin{itemize}
\item If $\D u,\D v<0$, then $\theta-u-v$ rises, so $z$ does not leave and $\D w\ge0$. So $\D\Phi>2\D w-\D w\ge0$.
\item If $\D u<0\le\D v$, then $\D\Phi>\D w+0-\D w=0$. The case $\D v<0\le\D u$ is symmetric.
\item Let $\D u,\D v\ge0$, and suppose that $z$ does not enter. If $z$ is present at both ends, then $\D w\le0$. If $z$ leaves, then $\D w<0$. Otherwise $\D w=0$. So $\D\Phi\ge0$.
\end{itemize}

\emph{Type C.} Here $f=w$ at $a$ and $f=-w$ at $c$.
\begin{itemize}
\item If $\D u,\D v<0$, then $\D\Phi>\D w-\D w=0$.
\item If $\D u,\D v\ge0$, then $\D\Phi\ge0$.
\item If $\D u<0\le\D v$, then $v-u$ rises, $z$ does not leave and $\D w\ge0$, so $\D\Phi>\D w\ge0$.
\item Let $\D v<0\le\D u$, and suppose that $z$ does not enter. Then $v-u$ falls, so $\D w\le0$, whether $z$ is present at both ends, leaves, or is absent at both ends. So $\D\Phi>-\D w\ge0$.
\end{itemize}

If a cycle has no exceptional edge, then $\Phi$ is constant on it, so $u$ and $v$ never fall, and so they are constant. This contradicts Lemma \ref{lem:const} with $X=\{a,c\}$. Since $z$ enters on an exceptional edge, $z$ varies.
\end{proof}

An \emph{absent phase} is a maximal stretch $e,\dots,x$ of consecutive communities of the cycle without $z$. The predecessor $e^-$ of $e$ and the successor of $x$ contain $z$. On the phase $w=0$, and $z$ leaves on $e^-\to e$. By Lemma \ref{lem:leave} no centre leaves on an edge inside an absent phase, and a centre that is eaten by $z$ does not leave on $e^-\to e$ either.

\begin{lemma}\label{lem:phase}
Let $x\to y$ be an edge inside an absent phase.
\begin{enumerate}[label=(\roman*)]
\item If $u(y)<u(x)$, then $a\in y$, and a predator leaf of $a$ with $\theta_\ell<u(y)$ enters.
\item If $u(y)>u(x)$ and $a$ has no prey leaves, then $a$ enters.
\end{enumerate}
The same holds for $c$ and $v$.
\end{lemma}
\begin{proof}
All functions $g$ belong to the centre $a$, and $w=0$ at both ends.

(i) Species $a$ is in $x$, and it stays by Lemma \ref{lem:leave}. So $g_y(u(y))=0=g_x(u(x))<g_x(u(y))$, that is, the value of $g$ at the level $u(y)$ fell. A prey leaf that leaves has $\theta_\ell\le u(y)$ and contributes 0 at this level. So a predator leaf that contributes there entered.

(ii) Species $a$ is in $y$. Suppose $a\in x$. Then $g_x(u(x))=0=g_y(u(y))<g_y(u(x))$, so the value of $g$ at the level $u(x)$ rose. Since there are no prey leaves, a predator leaf with $\theta_\ell<u(x)$ left. But then $\theta_\ell\ge u(y)>u(x)$ by (F1), a contradiction.
\end{proof}

\subsection{Proof of case (a)}\label{sec:casea}

Let $a$ be a centre that eats $z$ and eats none of its leaves. The type is D or C, and $c$ is arbitrary. By Lemma \ref{lem:phi} $z$ varies. We need a level $\bar u\ge0$, a threshold $\kappa\ge0$ and a set of \emph{high} communities of the cycle, at least one, such that at every community of the cycle the following holds.

\fact{H} \emph{If $w\le\kappa$, then $u\le\bar u$. If $w>\kappa$, then $u\ge\bar u$. If the community is high, then $w>\kappa$ and $u>\bar u$.}

\begin{lemma}\label{lem:high}
Let $a$ eat $z$. Condition (H) can be satisfied in each of these cases:
\begin{enumerate}[label=(\roman*)]
\item $\beta_a+\sum\theta_\ell/d_\ell\le0$, where the sum is over all prey leaves $\ell$ of $a$. Here $\bar u=0$, $\kappa$ is the negative of the left side, and ``high'' means that $a$ is present.
\item $a$ has no prey leaves and $\beta_a>0$. Here $\bar u=\theta_0$ is the smallest $\theta_\ell$ among the predator leaves of $a$, $\kappa=-G^a(\theta_0)$, and ``high'' means $u>\theta_0$.
\end{enumerate}
If $a$ has no prey leaves, then (i) or (ii) applies.
\end{lemma}
\begin{proof}
(i) If $a\in t$, then $0=g^a_t(u)+w<g^a_t(0)+w\le-\kappa+w$. So $w>\kappa$ whenever $a$ is present, and $u=0$ whenever $w\le\kappa$. This gives (H), and there is a high community since $a$ occurs.

(ii) We have $g^a_t(0)=\beta_a>0$ for all $t$, so $a$ never leaves by (F4). Since it occurs, it is always present. It has a leaf, which is a predator leaf. No predator leaf contributes at the level $\theta_0$, so $g^a_t(\theta_0)=G^a(\theta_0)=-\kappa$ for all $t$. As $g^a_t(u)=-w$ and $g^a_t$ is strictly decreasing, the relations $u>\theta_0$, $u=\theta_0$, $u<\theta_0$ are equivalent to $w>\kappa$, $w=\kappa$, $w<\kappa$ respectively. Where the predator leaf with threshold $\theta_0$ is present, $u>\theta_0$, so there is a high community. Where it leaves, $u\le\theta_0$, so $\kappa\ge w\ge0$.
\end{proof}

From now on (H) holds. Since $\kappa\ge0$, species $z$ is in every high community. Where $z$ is absent, $w=0\le\kappa$ and $u\le\bar u$. The functions $g_t,G,\gu_t,\gl_t$ refer to the centre $c$, and $\chi_t=g_t(v^*)$ with $v^*$ defined below for each type.

\subsubsection*{Type D}

We have $r_z=\theta-u-v-dw$. By (F4) $g_t(v)=-w$ if $c\in t$, and $g_t(0)\le-w$ if $c$ leaves at $t$. Put $\theta'=\theta-\bar u$ and $v^*=\theta'-d\kappa\le\theta'$.

\fact{D1$'$} \emph{At a high community $v<v^*$.} Indeed $v=\theta-u-dw<\theta-\bar u-d\kappa$. So $v^*>0$ and $\theta'>0$.

\fact{D2$'$} \emph{If $v(y)\ge v^*$, then $w(y)\le\kappa$ and $\chi_y\ge-\kappa$.} If $w>\kappa$, then $z\in y$, $u\ge\bar u$ and $dw=\theta-u-v\le\theta'-v^*=d\kappa$, a contradiction. As $v^*>0$, we have $c\in y$, and $\chi_y\ge g_y(v)=-w\ge-\kappa$.

\fact{D3$'$} \emph{If $z\in y$ and $v(y)<v^*$, then $w(y)>\kappa$. If moreover $c\in y$ or $c$ leaves at $y$, then $\chi_y<-\kappa$.} If $w\le\kappa$, then $u\le\bar u$ and $dw=\theta-u-v>\theta'-v^*=d\kappa$, a contradiction. If $c\in y$, then $\chi_y<g_y(v)=-w<-\kappa$. If $c$ leaves, then $\chi_y<g_y(0)\le-w<-\kappa$.

\fact{D4$'$} \emph{If $z$ leaves at $e$, then $v(e)\ge\theta'\ge v^*$, $c\in e$ and $g_e(v^*)\ge0$.} We have $\theta\le u+v$ at $e$, and $u(e)\le\bar u$. So $v(e)\ge\theta'>0$ and $g_e(v^*)\ge g_e(v(e))=0$. In particular $\chi_e\ge-\kappa$.

\fact{D5$'$} \emph{We have $\chi_t<-\kappa$ for some $t$.} Suppose not. By (D1$'$) and (D3$'$), $c$ is absent from high communities. There is a high community, and $c\in e$ for the community $e$ in (D4$'$), so $c$ leaves on some edge $x\to y$. There $v(y)=0<v^*$, so $z\notin y$ by (D3$'$). By Lemma \ref{lem:leave}, $z\in x$. So $z$ leaves at $y$, and (D4$'$) gives $c\in y$, a contradiction.

\smallskip
By (D4$'$) and (D5$'$) there is an edge $x\to y$ with $\chi_x\ge-\kappa>\chi_y$. By (F5) there are two possibilities. Either a prey leaf of $c$ with $\theta_\ell>v^*$ leaves, and then $v(y)>v^*$, which contradicts (D2$'$). Or a predator leaf of $c$ with $\theta_\ell<v^*$ enters. So $c$ has predator leaves with $\theta_\ell<v^*$. The one with the smallest $\theta_\ell$ leaves at some $y_2$. Then $c$ is in the community before $y_2$, $v(y_2)\le\theta_\ell<v^*$, and $y_2$ has no predator leaves of $c$, so $g_{y_2}=\gu_{y_2}\ge G$.

\case{Case $z\in y_2$.} By (D3$'$), $G(v^*)\le\chi_{y_2}<-\kappa$. As $\chi_e\ge-\kappa$ in (D4$'$), some prey leaf of $c$ with $\theta_\ell>v^*$ occurs. The one with the largest $\theta_\ell$ leaves at some $y_1$ with $v(y_1)>v^*$, and $y_1$ has no prey leaves of $c$. So $\chi_{y_1}\le G(v^*)<-\kappa$, which contradicts (D2$'$).

\case{Case $z\notin y_2$.} Let $e$ be the first community of the absent phase of $y_2$. By (D4$'$), $\gu_e(v^*)\ge g_e(v^*)\ge0$. At $y_2$ we have $w=0$, so $g_{y_2}(v(y_2))=0$ or $g_{y_2}(0)\le0$, and $v(y_2)<v^*$, $0<v^*$ give $\gu_{y_2}(v^*)=g_{y_2}(v^*)<0$. So between $e$ and $y_2$ there is an edge $x\to y$ with $\gu_x(v^*)\ge0>\gu_y(v^*)$. On it a prey leaf of $c$ with $\theta_\ell>v^*$ leaves, so $v(y)>v^*$, $c\in y$, $g_y(v(y))=0$ and $\gu_y(v^*)\ge g_y(v^*)>0$, a contradiction.

\subsubsection*{Type C}

Here $a$ eats $z$ and $z$ eats $c$. We have $r_z=v-u-\theta-dw$. By (F4) $g_t(v)=w$ if $c\in t$, and $g_t(0)\le w$ if $c$ leaves at $t$. Put $\theta'=\theta+\bar u$ and $v^*=\theta'+d\kappa\ge\theta'$.

\fact{C1$'$} \emph{If $z$ leaves at $e$, then $0\le v(e)\le\theta'$ and $g_e(\theta')\le0$. So $\theta'\ge0$ and $v^*\ge0$.} First, $v(e)\le\theta+u(e)\le\theta'$. If $c\in e$, then $g_e(v(e))=0$. If $c$ leaves at $e$, then $g_e(0)\le0$. Both give the claim.

Otherwise $c$ is in neither $e^-$ nor $e$. Then $-u(e^-)-\theta=d\,w(e^-)>0\ge-u(e)-\theta$, so $u(e^-)<u(e)$ and $a\in e$. We show that this is impossible. In case (i) of Lemma \ref{lem:high} it contradicts $w(e)=0\le\kappa$. In case (ii) we have $a\in e^-$, and
\[ g^a_{e^-}(u(e))<g^a_{e^-}(u(e^-))=-w(e^-)<0=g^a_e(u(e)). \]
As $a$ has no prey leaves, a predator leaf of $a$ with $\theta_\ell<u(e)$ left at $e$. But then $u(e)\le\theta_\ell$ by (F1), a contradiction.

\fact{C2$'$} \emph{At a high community $c$ is present, $v>v^*$ and $\chi>\kappa$.} We have $v=\theta+u+dw>\theta+\bar u+d\kappa=v^*\ge0$, and $\chi>g(v)=w>\kappa$.

\fact{C3$'$} \emph{If $v(y)\le v^*$, then $w(y)\le\kappa$. If moreover $c\in y$ or $c$ leaves at $y$, then $\chi_y\le\kappa$.} If $w>\kappa$, then $z\in y$, $u\ge\bar u$ and $v=\theta+u+dw>v^*$, a contradiction. The second claim holds because $\chi_y\le g_y(v(y))\le w(y)$. In particular $\chi_y\le\kappa$ if a predator leaf of $c$ with $\theta_\ell<v^*$ leaves at $y$, since $c$ was present before and $v(y)\le\theta_\ell$.

\fact{C4$'$} \emph{If $z\in y$ and $v(y)>v^*$, then $w(y)>\kappa$.} Otherwise $u\le\bar u$ and $v=\theta+u+dw\le v^*$.

\smallskip
Let $z$ leave at $e$. By (C1$'$), $\chi_e\le g_e(\theta')\le0\le\kappa$, and by (C2$'$) $\chi>\kappa$ somewhere. So there is an edge $x\to y$ with $\chi_x\le\kappa<\chi_y$. By (F5) a predator leaf of $c$ with $\theta_\ell<v^*$ leaves, which (C3$'$) excludes, or a prey leaf of $c$ with $\theta_\ell>v^*$ enters. So $c$ has such prey leaves. The prey leaf with the largest $\theta_\ell$ leaves at some $y_1$. Then $v(y_1)>v^*\ge0$, $c\in y_1$, the community $y_1$ has no prey leaves of $c$, and $G(v(y_1))\ge g_{y_1}(v(y_1))=w(y_1)$.

\case{Case $z\in y_1$.} By (C4$'$), $G(v^*)>G(v(y_1))\ge w(y_1)>\kappa$. As $\chi_e\le\kappa$, a predator leaf of $c$ with $\theta_\ell<v^*$ occurs. The one with the smallest $\theta_\ell$ leaves at some $y_2$ without predator leaves of $c$, so $\chi_{y_2}\ge G(v^*)>\kappa$, which contradicts (C3$'$).

\case{Case $z\notin y_1$.} Let now $e$ be the first community of the absent phase of $y_1$. By (C1$'$), $\gl_e(\theta')\le g_e(\theta')\le0$. At $y_1$ we have $\gl_{y_1}=g_{y_1}$, $g_{y_1}(v(y_1))=0$ and $v(y_1)>v^*\ge\theta'$, so $\gl_{y_1}(\theta')>0$. So between $e$ and $y_1$ there is an edge $x\to y$ with $\gl_x(\theta')\le0<\gl_y(\theta')$. On it a predator leaf of $c$ with $\theta_\ell<\theta'$ leaves, so $v(y)<\theta'$ and $c$ was present before. As $w(y)=0$, we have $g_y(v(y))=0$ or $g_y(0)\le0$, so $\gl_y(\theta')\le g_y(\theta')\le0$, a contradiction. This proves case (a) of Theorem \ref{thm:broom}.

\begin{remark}
In case (i) of Lemma \ref{lem:high} the proof uses nothing else about $a$. So for every double broom, a reduced cycle (Lemma \ref{lem:red}) also cannot exist if some centre $q$ that eats $z$ satisfies $\beta_q+\sum\theta_\ell/d_\ell\le0$, with the sum over its prey leaves, that is, if this centre cannot persist without $z$.
\end{remark}

\subsection{Proof of case (c)}\label{sec:casec}

No centre is mixed. By cases (a) and (b) we may assume that the centres that eat $z$ have only prey leaves and the centres eaten by $z$ have only predator leaves. By Lemma \ref{lem:phi} there is an exceptional edge $x\to y$. Let $e,\dots,x$ be the absent phase that ends at $x$.

\subsubsection*{Type D: both centres have only prey leaves}

From $d\,w(y)=\theta-u(y)-v(y)>0$ and $\D u,\D v\ge0$ we get $u(x)+v(x)<\theta$. As $z$ leaves at $e$, $u(e)+v(e)\ge\theta$. So $u$ or $v$ falls on some edge of the phase. By Lemma \ref{lem:phase}(i) that centre has a predator leaf, a contradiction.

\subsubsection*{Type C: \texorpdfstring{$a$}{a} has only prey leaves, \texorpdfstring{$c$}{c} only predator leaves}

Write $\eta=\beta_z$, so $r_z=\eta+v-u-dw$. Here $g^c_t(0)=\beta_c$ and $g^c_t\le G^c$, while $g^a_t\ge G^a$ and $g^a_t(0)\ge\beta_a$. For the centre $a$ the function in (F4) is $f=w$, and for $c$ it is $f=-w$.

\case{Step 1. For every exceptional edge $x\to y$ with phase $e,\dots,x$ the following holds: $c\notin e$, species $c$ enters in the phase, $\beta_c>0$, $\eta>0$, species $a$ is in every community of the phase, and $u(e)\ge\eta$.}
From $\D u\ge0>\D v$ we get $\eta+v(x)-u(x)>\eta+v(y)-u(y)=d\,w(y)>0$, and $\eta+v(e)-u(e)\le0$ since $z$ leaves at $e$. So $v$ rises or $u$ falls on some edge of the phase. By Lemma \ref{lem:phase}(i) $u$ cannot fall. So $v$ rises on some edge $x'\to y'$ of the phase, and $c$ enters there by Lemma \ref{lem:phase}(ii). So $0=g^c_{y'}(v(y'))<g^c_{y'}(0)=\beta_c$.

By Lemma \ref{lem:leave}, $c$ does not leave in the phase or at $e$, so $c\notin e$ and $c\notin e^-$. So $d\,w(e^-)=\eta-u(e^-)>0$, and $u(e)\ge\eta>u(e^-)\ge0$. So $\eta>0$ and $a\in e$, and $a$ stays in the phase by Lemma \ref{lem:leave}.

\smallskip
Fix such a phase.

\case{Step 2. The largest threshold $\Theta$ of a prey leaf of $a$ satisfies $\Theta>\eta$ and $G^a(\Theta)<0$.}
We first show that $e$ contains a prey leaf of $a$. Suppose not. If $a\in e^-$, then
\[ g^a_{e^-}(u(e))<g^a_{e^-}(u(e^-))=-w(e^-)<0=g^a_e(u(e)). \]
So the value of $g^a$ at $u(e)$ rose, and as $a$ has no predator leaves, a prey leaf entered, which is then in $e$. This is a contradiction. If $a\notin e^-$, then $a$ enters at $e$ and $\beta_a=g^a_e(0)>g^a_e(u(e))=0$. So $g^a_t(0)>0$ for all $t$, and $a$ never leaves by (F4). This contradicts $a\notin e^-$ and $a\in e$.

So some prey leaf $\ell$ of $a$ is in $e$. Then $\Theta\ge\theta_\ell>u(e)\ge\eta$, and $G^a(\Theta)\le g^a_e(\Theta)<g^a_e(u(e))=0$.

\case{Step 3. Let $\delta=-G^a(\Theta)$. Then $0<\delta<\beta_c$.}
The prey leaf with threshold $\Theta$ leaves at some $y_1$. There $u(y_1)\ge\Theta>0$ and no prey leaf of $a$ is present, so $w(y_1)=-G^a(u(y_1))\ge\delta>0$. So $z\in y_1$ and $v(y_1)=d\,w(y_1)+u(y_1)-\eta>0$. So $c\in y_1$ and $\delta\le w(y_1)=g^c_{y_1}(v(y_1))<\beta_c$.

\case{Step 4. Conclusion.}
As $c\notin e$ and $c$ enters, $c$ leaves on some edge $t\to y_3$. There $v(y_3)=0$ and $w(y_3)\ge\beta_c>\delta>0$. So $z\in y_3$ and $u(y_3)=\eta-d\,w(y_3)<\eta$.

If $a\in y_3$, then $g^a_{y_3}(u(y_3))=-w(y_3)<-\delta=G^a(\Theta)\le g^a_{y_3}(\Theta)$, so $u(y_3)>\Theta>\eta$, a contradiction. So $a\notin y_3$ and $d\,w(y_3)=\eta$, hence $\eta/d\ge\beta_c$.

If $a\in t$, then $a$ leaves at $y_3$ and $\beta_a+w(y_3)\le0$. But $\beta_a>\beta_a-d_a\Theta=-\delta>-w(y_3)$, a contradiction. So $a\notin t$, while $c\in t$.

If $z\in t$, then $w(t)=(\eta+v(t))/d>\eta/d\ge\beta_c>g^c_t(v(t))=w(t)$, a contradiction.

So $z\notin t$, and on $t\to y_3$ species $z$ enters, $\D u=0$ and $\D v<0$. This edge is exceptional, so $a\in t$ by Step 1, a contradiction.

\subsubsection*{Type Z: both centres have only predator leaves}

For both centres $f=-w$, $g_t(0)=\beta_q$ and $g_t\le G$. From $\D u,\D v<0$ on the exceptional edge we get $u(x)+v(x)-\zeta>d\,w(y)>0$, and $u(e)+v(e)\le\zeta$. So $u$ or $v$ rises in the phase, say $v$. By Lemma \ref{lem:phase}(ii) $c$ enters in the phase, and $\beta_c>0$ as in Step 1 above. By Lemma \ref{lem:leave}, $c\notin e$ and $c\notin e^-$. So $d\,w(e^-)=u(e^-)-\zeta>0$ and $0\le u(e)\le\zeta<u(e^-)$. So $a\in e^-$, and $a$ does not leave at $e$ by Lemma \ref{lem:leave}. Hence $0<u(e)\le\zeta$.

Now $g^a_{e^-}(u(e))>g^a_{e^-}(u(e^-))=w(e^-)>0=g^a_e(u(e))$. So the value of $g^a$ at $u(e)$ fell, and as $a$ has no prey leaves, a predator leaf of $a$ with $\theta_\ell<u(e)$ entered. Let $\theta_0$ be the smallest threshold of the predator leaves of $a$. Then $\theta_0<u(e)\le\zeta$.

The predator leaf with threshold $\theta_0$ leaves at some $y_2$. There $u(y_2)\le\theta_0$ and no predator leaf of $a$ is present, and so $G^a(u(y_2))\le w(y_2)$ by (F4), also if $a$ leaves there. So $w(y_2)\ge G^a(\theta_0)$.

Species $c$ varies, so it leaves at some $y_3$, and $w(y_3)\ge\beta_c>0$. So $z\in y_3$ and $u(y_3)=\zeta+d\,w(y_3)>\zeta>0$. Hence $a\in y_3$ and
\[ w(y_3)=g^a_{y_3}(u(y_3))\le G^a(u(y_3))<G^a(\zeta)<G^a(\theta_0)\le w(y_2). \]
So $w(y_2)>\beta_c>0$. Then $z\in y_2$, and $c\notin y_2$, since $c\in y_2$ would give $w(y_2)=g^c_{y_2}(v(y_2))<\beta_c$. So $d\,w(y_2)=u(y_2)-\zeta\le\theta_0-\zeta<0$, a contradiction. This proves case (c) and Theorem \ref{thm:broom}. \qed

\section{Scope and open questions}

The proofs of the theorems are not formalized. The statements for the graph $\CG$ use Theorem 3.2 of \cite{bortolan}. All species limit themselves ($a_{ii}<0$), the interactions are linear, and every interaction is a predator-prey pair. The cycles are cycles of community replacement, and the full system still has one globally attracting equilibrium for each choice of the species present.

``Admits a cycle'' means that some parameters give a cycle. Which orientations of a given graph allow one is not classified. For graphs with a loop the example is a directed food cycle, in which each species eats the next one, and Theorem \ref{thm:admit} makes no statement on loops with other directions of eating.

The double brooms with a mixed centre outside cases (a) and (b) of Theorem \ref{thm:broom} are open. The smallest of them has six species.

The folder \texttt{laif/invasion-cycles-food-webs} of the repository \url{https://github.com/ssenge/LAIF} contains scripts that check every equilibrium and every inequality of the examples in Section \ref{sec:cycles} in exact rational arithmetic, and confirm for all trees with at most 10 vertices that both colour classes have at least 3 vertices exactly when the tree contains $P_6$, $\tH$ or $\tS$.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}\small\setlength{\itemsep}{1pt}
\bibitem{bortolan} M. C. Bortolan, P. Kalita, J. A. Langa, R. O. Moura. Preventing cycles in Lotka-Volterra systems. arXiv:2611.26473, 2026.
\bibitem{spaak} J. W. Spaak, S. J. Schreiber. Building modern coexistence theory from the ground up: The role of community assembly. Ecology Letters 26(11), 1840--1861, 2023.
\bibitem{ramirez} J. Ramirez Osorio. Coexistence and extinction in stochastic Lotka-Volterra systems with Volterra-Lyapunov stable interactions. arXiv:2610.28174, 2026.
\end{thebibliography}
\end{document}